\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=25.8mm,bottom=26.4mm,headheight=15pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,enumitem}
\usepackage{microtype,xcolor,tikz,fancyhdr,titlesec}
\input glyphtounicode
\titleformat{\section}{\sffamily\bfseries\large\color{ink}}{\textcolor{sea}{\thesection}}{.75em}{}
\titleformat{\subsection}{\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.75em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .4ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex}{.65ex}
\titlespacing*{\paragraph}{0pt}{1.7ex plus .4ex}{.6em}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf,hypcap=false,labelsep=period]{caption}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{173642}
\definecolor{sea}{HTML}{006C67}
\definecolor{rust}{HTML}{A34322}
\definecolor{muted}{HTML}{506875}
\definecolor{pale}{HTML}{E9F3F2}
\hypersetup{pdftitle={The Cayley model of arithmetic expression geometry: cyclic readings and integral hyperbolic coordinates},pdfauthor={Mingli Yuan},pdfsubject={From the dyadic Cayley domain to integral hyperbolic coordinates},pdfkeywords={MSC2020: 51M10, 11D09, 20H10, 30C20, Cayley tree, Hecke group, Lorentz lattice, cyclic readings},colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt}
\newtheoremstyle{result}{6pt}{6pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\front}[1]{\thispagestyle{plain}
\noindent{\small\sffamily\color{sea}Arithmetic expression geometry\hfill 23 December 2026\enspace\textperiodcentered\enspace v2c}\par
\vspace{7pt}\hrule height .5pt\vspace{12pt}
\noindent{\LARGE\bfseries\color{ink}\linespread{1.10}\selectfont #1\par}
\vspace{10pt}\noindent{\large\href{https://orcid.org/0000-0002-6202-5671}{Mingli Yuan}}\par\vspace{10pt}}
\newenvironment{summary}{\begingroup\small\noindent\textbf{Abstract.}\enspace}{\par\endgroup}
\newcommand{\keywords}[1]{\par\smallskip\noindent{\small\textit{Keywords.} #1}\par}

\newcommand{\Lam}{\Lambda}
\newcommand{\B}[2]{\langle #1,#2\rangle}
\newcommand{\arsh}{\operatorname{arsinh}}
\newcommand{\arch}{\operatorname{arcosh}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Disk}{\mathbb D}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\CC}{\mathbb C}
\newcommand{\dD}{d_\Omega}
\newcommand{\areg}{\operatorname{dist}}

\newcommand{\End}{\Sigma}
\newcommand{\PE}{\mathbb T_\Omega}
\newcommand{\WE}{\mathcal W_\Omega}

\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}\setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}}
\begin{document}
\front{The Cayley model of arithmetic\\ expression geometry\\[5pt]
{\large\normalfont\itshape Cyclic readings and integral hyperbolic coordinates}}
\begin{summary}
Starting from the marked tree of the dyadic Cayley domain, we glue
regular ideal quadrilaterals by matching perpendicular feet. Integral
timelike centres represent observers and odd spacelike unit normals
represent directed edges. Their pairing gives the arithmetic reading
$a(x+iy)=-x/y$. Two consecutive readings recover a point. For odd $m$,
observers with reading $m$ on the integral orbit correspond to positive
divisors of $(m^2+1)/2$. Divisor exchange fixes a Pell orbit on which
multiplication by $1-\sqrt2$ takes an observer to a wall normal and
that normal to the preceding observer.

Among words sharing $n$ initial letters, the largest Euclidean separation
of their Klein limits is $2/\sqrt{1+(2n-1)^2}$ for every $n\ge1$.
A commutator ray attains the bound. Collapsing each closed gap of
the prime-end circle gives the Klein circle, with one collapsed arc
over each rational point. The Euclidean landing and the Klein point
together determine every prime end. For three marked points we compute
the least uniform error in matching their readings by one isometry.
It exceeds $0.25803$, although every pair can be matched exactly.
\end{summary}

\section{One tree and two realizations}\label{sec:start}
The dyadic Cayley domain \cite[\S2]{ideal} comes with a rooted tree.
Its four directions are marked in cyclic order $A,B,A^{-1},B^{-1}$.
A history is a reduced word. After the first letter there are three
choices at each step, since we cannot retrace the last edge. Finite
histories form the free group $G=F(A,B)$. Infinite histories form the
end space $\End$ of its Cayley tree. Write $\alpha|n$ for the prefix
of length $n$ whenever defined.

\paragraph{The dyadic domain.}
Give the four directions the complex values $1,i,-1,-i$, respectively,
denoted by $\delta(s)$. For $g=s_1\cdots s_n$ put
\[
 D(g)=\sum_{j=1}^{n}2^{1-j}\delta(s_j),\qquad r_g=2^{-n},\qquad
 Q_g=\{z:\norm{z-D(g)}_1<r_g\},
\]
where $\norm{x+iy}_1=|x|+|y|$. Thus $D(1_G)=0$. Each new centre
lies at a corner of the preceding diamond. Take the union of the
\emph{open} diamonds,
\[
 \Omega=\bigcup_{g\in G}Q_g .
\]
The closure is the square $\norm z_1\le2$, but the boundary
$E_\Omega=\partial\Omega$ also reaches inside this square. For example,
the segment from $(1+i)/2$ to $1+i$ lies in $E_\Omega$
\cite[Prop.~2.2 and \S5]{ideal}. In rotated coordinates this is
the T-square construction studied in \cite{tsquare}.

\paragraph{What passes to the arithmetic model?}
We retain the root, the labels and their cyclic order. To build a
second realization we prescribe regular ideal quadrilaterals and
match the perpendicular feet of adjacent centres on their common
wall. This fixes the step length before any arithmetic value is
assigned. The two realizations have different distances between
corresponding centres, even at the first step.
\clearpage
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\input{tree0}\par\captionof{figure}{The same 53 words through depth three. The left panel shows one finite stage of the open dyadic domain. The right panel shows the regular tiling's centre tree in a conformal chart onto a filled square. The four curved walls enclose the root tile. The chart is given in Section~\ref{sec:boundary}.}\label{fig:squares}\end{minipage}\par\medskip

\paragraph{The arithmetic question.}
Fix a directed edge of the regular tree. Its perpendicular bisector
is a wall. The hyperbolic sine of signed distance from that wall
takes the values
\begin{equation}\label{eq:four}
 -1,\quad 3,\quad 7,\quad 3
\end{equation}
at the four neighbours of the root when the edge points from the
root in direction $A$. Why does $3$ occur twice?

In the upper half-plane the root will be $\eps=(-1+i)/\sqrt2$.
We write $\mathcal V$ for the centres in this chart. The reading
becomes $a(x+iy)=-x/y$. Two unit vector fields act on its values
by addition and positive scaling. These operations and their
cyclic readings define the part of arithmetic expression geometry
(AEG) used here.

\begin{theorem}[Fibre formula]\label{thm:intro}
For every odd integer $m$ put $N_m=(m^2+1)/2$. Then
\[
  \{\tau\in\mathcal V:a(\tau)=m\}
  =\left\{\frac{-m+i}{\sqrt2\,u}:
           u\in\ZZ_{>0},\ u\mid N_m\right\}.
\]
All other fibres on $\mathcal V$ are empty. In particular the number
of points with reading $m$ is the number of positive divisors of $N_m$.
\end{theorem}

Thus the repeated $3$ records the two scales $u=1,5$ on a single ray.
For $7$ the scales are $1,5,25$, only one of which occurs in the first
generation. Figure~\ref{fig:fibres} shows the difference.

\paragraph{Three boundary spaces.}
Write $\PE$ for the prime-end circle of $\Omega$ and
$\ell:\PE\to E_\Omega$ for Euclidean landing. By \cite[Thm.~3.2]{ideal}
there is a Cantor embedding $\iota:\End\to\PE$ such that
\[
 \ell(\iota(\alpha))=D_\infty(\alpha)
      :=\lim_n D(\alpha|n).
\]
The regular tiling has its own ideal circle, the boundary of the Klein
disc $\Disk$. Section~\ref{sec:boundary} constructs a quotient
$\kappa:\PE\to\partial\Disk$ from the marking. The pair $(\ell,\kappa)$
separates all prime ends. Section~\ref{sec:cal} tests what a genuine
isometry between the two hyperbolic planes can preserve.

An isometry of the two hyperbolic planes induces a homeomorphism of
their intrinsic ideal circles. The marked quotient $\kappa$ collapses
the arcs described in \cite[Thm.~8.1]{ideal}. It therefore cannot be
the boundary map of such an isometry.
\clearpage
\section{From a cyclic tree to a hyperbolic tiling}\label{sec:readings}
\subsection{A regular ideal quadrilateral}
Use the Lorentz form $\B{P}{Q}=HH'-XX'-YY'$ for
$P=(H,X,Y)$ and $Q=(H',X',Y')$. On the upper sheet
$\mathcal H=\{P:\B{P}{P}=1,\ H>0\}$ the metric is the negative of
this form on tangent vectors. Its curvature is $-1$ and
$\cosh d(P,Q)=\B{P}{Q}$. Indeed, moving $P$ to $O=(1,0,0)$ by a
Lorentz isometry gives polar coordinates
$(\cosh t,\sinh t\cos\theta,\sinh t\sin\theta)$ with metric
$\dd t^2+\sinh^2t\,\dd\theta^2$. Radial geodesics and their images
are sections by planes through the origin. The Klein projection
$p=(X+iY)/H$ therefore draws geodesics as chords of the unit disc.

Take the regular ideal quadrilateral $\mathcal C$ with Klein
vertices $1,i,-1,-i$ and centre $O$. Its four sides have unit
spacelike normals
\[
 N_{s,t}=(1,s,t),\qquad s,t\in\{1,-1\},\qquad
 \mathcal C=\{P\in\mathcal H:\B{P}{N_{s,t}}\ge0\text{ for all }s,t\}.
\]
Reflection in such a side sends $P$ to $P+2\B{P}{N_{s,t}}N_{s,t}$.
The new centre is $O+2N_{s,t}=(3,2s,2t)$. The foot from each
centre on their common side is $(2,s,t)/\sqrt2$. Thus the step is
\[
                 D_0=2\arsh 1=\arch 3 .
\]
Label the sides in order by $A,B,A^{-1},B^{-1}$ starting at
$N_0=N_{1,-1}$ and going counterclockwise in the Klein disc.

\subsection{The gluing rule}
Across each free side reflect the tile, label the returning edge by
the inverse letter and extend the cyclic order. This matches the feet
of the two centres. For a fixed side a regular ideal quadrilateral
on the far side could otherwise slide along that side. The common foot
fixes its centre and hence the whole tile.

Here is a direct verification that this constructs a tiling.
The four open half-planes beyond the sides are disjoint. After
crossing one side, the three new outward half-planes lie inside the
one just entered and are disjoint from each other. In the Klein
disc this follows by subdividing the corresponding ideal interval
at the two new ideal vertices. Induction gives disjoint tile interiors
and a distinct tile for each reduced word.

Each tile contains the open ball of radius $D_0/2$ about its centre.
If a point lies outside the current closed tile, crossing the side
separating it from the tile strictly decreases its distance to the
centre, since that side is the perpendicular bisector. An infinite
sequence of such moves would put infinitely many disjoint balls
of fixed radius in a bounded ball. Hence every point belongs to a
tile. If a tile meets a ball of radius $R$ about $O$, then its centre
is within $2R$ of $O$, since all preceding sides separate the point
from the root and distance to the point decreases along the path.
This proves local finiteness.
The dual graph is precisely the given tree.

\medskip\par\noindent
\begin{minipage}[c]{.32\linewidth}
\centering
\begin{tikzpicture}[x=1.70cm,y=1.70cm,font=\small,line cap=round,line join=round]
\pgfmathsetmacro{\a}{1/sqrt(2)}
\pgfmathsetmacro{\b}{2*sqrt(2)/3}
\draw[muted!70,thin] (0,0) circle[radius=1];
\foreach \s/\colour in {-1/sea,1/rust}{
 \draw[draw=\colour,line width=.63pt,fill=\colour!7] (0,1)--({\s*\b},{1/3})--({\s*\b},{-1/3})--(0,-1)--cycle;
 \foreach \u in {-1,1}{\fill[\colour] ({\s*\b},{\u/3}) circle[radius=1.25pt];}
}
\draw[rust,line width=.97pt] (0,-1)--(0,1);
\foreach \u in {-1,1}{\fill[rust] (0,\u) circle[radius=1.4pt];}
\draw[ink,line width=.88pt,-{Stealth[length=1.45mm]}] (-\a,0)--(\a,0);
\draw[ink,thin](.104,0)--(.104,.104)--(0,.104);
\foreach \x/\name/\tone in {-\a/V/sea,0/C/ink,\a/W/rust}{
 \fill[\tone] (\x,0) circle[radius=1.65pt];
 \node[below=1.4pt,text=\tone] at (\x,0){$\name$};
}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.645\linewidth}
\raggedright\small
{\sffamily\bfseries\color{ink}Gluing along one complete geodesic}\par\smallskip
In a Klein chart centred at the common foot $C$, the two centres
are $(\mp 1/\sqrt2,0)$. The vertical diameter is their wall.
Reflection exchanges the tiles. The half-turn about $C$ also
exchanges them and preserves orientation. The two transformations
act differently on the ends of the wall.
\end{minipage}

\clearpage
\subsection{An oriented wall gives a reading}
For an edge $V\to W$ let $N=(W-V)/2$. Its Lorentz square is
$(2-2\cosh D_0)/4=-1$, and $\B{V}{N}=1$. The wall $N^\perp\cap
\mathcal H$ is its perpendicular bisector. Define
\[
 a_N(P)=\B{P}{N}=\tfrac12\big(\cosh d(P,W)-\cosh d(P,V)\big).
\]
The sign is positive on the side of $V$. Writing $m=a_N(P)$, we have
$P=\sqrt{1+m^2}\,F-mN$ with $F=(P+mN)/\sqrt{1+m^2}$ on the wall.
For any point $Z$ on it, $\B{P}{Z}=\sqrt{1+m^2}\B{F}{Z}$ is least
at $F$. Thus $\arsh m$ is signed distance. For $N_0$ the reading
is $H-X+Y$, giving \eqref{eq:four} directly.

\subsection{The upper half-plane and the arithmetic operations}
Let $\tau=x+iy\in\HH$, set $\zeta=\xi+i\eta=1+\sqrt2\,\tau$ and use
\[
 P(\tau)=\frac1{2\eta}(1+\xi^2+\eta^2,\ \xi^2+\eta^2-1,\ -2\xi).
\]
Then $P(\eps)=O$ and $a_{N_0}(P(\tau))=(1-\xi)/\eta=-x/y$.
Writing $a=a_{N_0}$, the unit fields $E=-y\partial_x$ and
$F=-y\partial_y$ for $g=(\dd x^2+\dd y^2)/y^2$ satisfy
\[
 Ea=1,\qquad Fa=a,\qquad |\nabla a|_g^2=1+a^2 .
\]
Their flows are $\Phi_t(x,y)=(x-ty,y)$ and
$\Psi_s(x,y)=(x,e^{-s}y)$. Direct substitution gives
\[
 a\circ\Phi_t=a+t,\qquad a\circ\Psi_s=e^s a,\qquad
 \Psi_s\Phi_t=\Phi_{e^s t}\Psi_s .
\]
These operations act on the reading even when their flows move a
point off the set of tile centres. For the isometries preserving the
tiling we now use a different action.
Set $J\tau=-1/\tau$, $T\tau=\tau+\sqrt2$, $U=JT$,
$\Gamma=\langle J,T\rangle$. The rightmost factor acts first.
In the $\zeta$ coordinate $U$ acts by $(\zeta-1)/(\zeta+1)$,
a quarter-turn about $i$. With $a_j=a(U^j\tau)$, indices modulo four,

\begin{equation}\label{eq:read}
  (a_0,a_1,a_2,a_3)
  =\eta^{-1}(1-\xi,\ 1+\xi,\ \xi^2+\eta^2+\xi,\ \xi^2+\eta^2-\xi).
\end{equation}

\begin{prop}[Reconstruction]\label{prop:rec}
The map $\tau\mapsto(a_0,a_1)$ is a bijection onto the open half-plane
$\{(b,c):b+c>0\}$. Successive values satisfy
\begin{equation}\label{eq:rec}
    (a_{j-1}+a_j)(a_j+a_{j+1})=2(1+a_j^2).
\end{equation}
Three consecutive readings give the coordinates
\begin{equation}\label{eq:lift}
 P=(H,X,Y)=\tfrac12(a_0+a_2,\ a_2-a_1,\ a_0-a_1)
       \ \in\ \mathcal H=\{H^2-X^2-Y^2=1,\ H>0\}.
\end{equation}
This map is onto $\mathcal H$ and one-to-one. The fourth value obeys
$a_1+a_3=a_0+a_2$.
\end{prop}
\begin{proof}
From $b=a_0,c=a_1$ recover $\eta=2/(b+c)$ and $\xi=(c-b)/(b+c)$.
Substitution gives \eqref{eq:rec} for $j=1$, hence for all $j$ by rotation,
and recovers $P(\tau)$ in \eqref{eq:lift}. Its inverse is
$\eta=1/(H-X)$, $\xi=-Y/(H-X)$. The opposite sums agree by
\eqref{eq:read}.
\end{proof}

\paragraph{Reading in four directions.}
The first reading fixes a ray $x=-a_0y$. The adjoining wall fixes
the scale $y=\sqrt2/(a_0+a_1)$. A third reading gives a linear
lift, and the fourth checks the opposite sum. For example
$\eps$ gives $(1,1,1,1)$ and $J\eps$ gives $(-1,3,7,3)$.
These are also the readings of the four neighbours against the
single fixed wall, taken in the clockwise order $U^jJ\eps$.
Thus moving the observer through a quarter-turn has the same effect
as moving the wall through the opposite quarter-turn.
\clearpage
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\input{tree1}\par\captionof{figure}{The same centres and walls in two charts of the regular tiling. All the curves shown as tree edges or wall sides are hyperbolic geodesics. The right chart draws them as chords.}\label{fig:discs}\end{minipage}\par\medskip

\subsection{The Hecke action and the two disc charts}
Differentiating $H-X=1/\eta$, $H+X=\eta+\xi^2/\eta$ and
$Y=-\xi/\eta$ gives
$\dd Y^2-\dd(H-X)\,\dd(H+X)=(\dd\xi^2+\dd\eta^2)/\eta^2=g$.
Likewise direct substitution gives

\begin{equation}\label{eq:distance}
 \B{P(\tau)}{P(\sigma)}
   =1+\frac{|\tau-\sigma|^2}{2\operatorname{Im}\tau\operatorname{Im}\sigma}
   =\cosh d_g(\tau,\sigma).
\end{equation}
The Poincar\'e and Klein coordinates are

\begin{equation}\label{eq:discs}
 w=\frac{\tau-\eps}{\tau-\bar\eps}=\frac{X+iY}{H+1},
 \qquad p=\frac{X+iY}{H}=\frac{2w}{1+|w|^2}.
\end{equation}
In the first the metric is $4|\dd w|^2/(1-|w|^2)^2$.
In the second the three readings alone give
$p=(a_2-a_1+i(a_0-a_1))/(a_0+a_2)$. Inverting \eqref{eq:lift}
and substituting the actions of $U$ and $J$ gives

\begin{equation}\label{eq:forms}
 (a_0,a_1,a_2,a_3)
 =(H-X+Y,\ H-X-Y,\ H+X-Y,\ H+X+Y).
\end{equation}
We denote the linear forms on the right by $a_j(P)$ as well.
The actions of $U,J$ become
\begin{equation}\label{eq:mat}
 U=\mat{1&0&0\\0&0&1\\0&-1&0},
 \qquad J=\mat{3&-2&2\\2&-2&1\\-2&1&-2}.
\end{equation}
Indeed $U$ shifts the readings and $J$ sends $\zeta$ to
$(\zeta-3)/(\zeta-1)$. In the disc $w(U\tau)=-iw(\tau)$,
$w(J\eps)=(1-i)/2$ and $p(J\eps)=(2-2i)/3$. The matrix of $J$ is the
half-turn about $(2,1,-1)/\sqrt2$. It carries the root tile to the
tile across wall $A$. In particular the Hecke group with parameter
$2\cos(\pi/4)$ \cite{rosen} realizes the gluing rule.

\paragraph{Where the integers enter.}
At $O$ choose the two orthogonal unit tangent directions towards
Klein vertices $1,i$. Together with $O$ they span the lattice
$L=\ZZ^3$. The other such choices give signed permutations of the
spatial axes. Moving to a neighbouring tile preserves $L$ by
\eqref{eq:mat}. Thus the same lattice is obtained starting at any tile.
The scale of a wall normal was fixed by its unit Lorentz norm.
\clearpage
\section{Timelike centres and spacelike walls}\label{sec:tree}
Let $\Lam=\mathcal H\cap L$ be the set of future integral timelike
unit vectors. The matrices in \eqref{eq:mat} preserve the sheet and
the lattice, and have determinant one. Calegari \cite{calegari}
discusses transitivity and the nearest noncentral vector $(2,2,3)$
in space-first order. We give the descent in terms of the readings.

\begin{theorem}[Integral descent and adjacency]\label{thm:tree}
The tile centres are exactly $P(\mathcal V)=\Gamma O=\Lam$.
Two distinct elements of $\Lam$ have minimum possible distance
precisely when their pairing is $3$. These are the edges of the
four-regular tree of Section~\ref{sec:readings}.
\end{theorem}
\begin{proof}
The rotations of the root and the half-turn $J$ move the root tile
across each of its four sides. They preserve the tiling by uniqueness
of the gluing rule, so $\Gamma O$ is the set of centres.

If $P=(H,X,Y)\in\Lam$ and $H>1$, neither spatial coordinate vanishes.
Otherwise two nonnegative integer squares differ by $1$, forcing $H=1$.
Hence
\[
 (|X|+|Y|)^2=H^2-1+2|XY|>H^2.
\]
Exactly one reading in \eqref{eq:forms} is negative. Indeed the
smallest is $H-|X|-|Y|$, and the next is at least
$H-\big||X|-|Y|\big|>0$. If the negative reading has index $j$,
the height after applying $JU^j$ is
\begin{equation}\label{eq:drop}
  H(JU^jP)=H+2a_j(P)=3H-2(|X|+|Y|)<H .
\end{equation}
The result is on the upper sheet, so iteration terminates at $O$.
Inverting this finite sequence proves transitivity.

At $O$ the pairing is the height of the other point. Height $2$
would require two squares summing to $3$. At height $3$ we obtain
exactly $(3,\pm2,\pm2)$, all the rotations of $JO$.

These four points are exactly the neighbouring centres at $O$, so
transitivity identifies the edges everywhere.
\end{proof}

\begin{cor}[Free generators]\label{cor:free}
The transformations
\begin{equation}\label{eq:AB}
       A=JU^2,\qquad B=U^{-1}AU=U^3JU^3
\end{equation}
act freely and transitively as a free group on $\Lam$.
The vertex map $g\mapsto gO$ identifies the graph in
Theorem~\ref{thm:tree} with the Cayley graph for $A,B$.
In addition,
\begin{equation}\label{eq:comm}
       ABA^{-1}B^{-1}=(JU)^4=T^4 .
\end{equation}
\end{cor}
\begin{proof}
The images of $O$ by $A,B,A^{-1},B^{-1}$ are respectively
$(3,2,-2)$, $(3,2,2)$, $(3,-2,2)$ and $(3,-2,-2)$. Right multiplication
by a letter therefore follows one of the four edges at $gO$.
A reduced word traces a path without backtracking. Since the graph
is a tree, such a path reaches each vertex in exactly one way from
$O$. Expanding the commutator and using $U^4=J^2=1$ proves
\eqref{eq:comm}.
\end{proof}

\paragraph{The full group.}
Any determinant-one integral Lorentz isometry preserving the sheet
can be left multiplied by an element of $\Gamma$ taking its first
column to $O$. The stabilizer of $O$ consists of the four proper
signed permutations on the spatial plane, generated by $U$. Hence
$\Gamma$ is this full group. Conjugation by $U^{-1}$ cycles
$A,B,A^{-1},B^{-1}$ by \eqref{eq:mat}. Thus
$\Gamma=G\rtimes\langle U\rangle$ and $[\Gamma:G]=4$.
\clearpage
\begin{prop}[Central cell]\label{prop:cell}
The Dirichlet cell of $O$ for $\Lam$ is $\mathcal C$. It is cut out
by $a_j\ge0$ for $0\le j<4$, equivalently $|X|+|Y|\le H$.
\end{prop}

\begin{proof}
The difference $\B{P}{JO}-\B{P}{O}$ equals $2a_0(P)$.
Rotating the neighbour gives the other three tests. To see that they
suffice, write $V=(h,x,y)\in\Lam$. Both $|x|,|y|$ are at most
$h-1$ by integrality. For a point passing all four tests,
\[
 \B{P}{V}-H=H(h-1)-Xx-Yy
      \ \ge\ (h-1)(H-|X|-|Y|)\ \ge\ 0 .
\]
Now apply \eqref{eq:distance} and \eqref{eq:discs}.
\end{proof}

\paragraph{The other Lorentz sign.}
Let $\mathcal N$ consist of the integral vectors $N=(h,x,y)$ with
$\B{N}{N}=-1$ and odd $h$. Then $x,y$ are odd by reduction modulo
four. Each $P\in\Lam$ has odd time and even spatial coordinates
by the same test applied to square $+1$. Thus $(gN)_0=\B{g^{-1}O}{N}$
has the parity of $h$ for $g\in\Gamma$.

\begin{prop}[Directed edges and odd normals]\label{prop:dual}
The correspondence
\[
       (V\to W)\longmapsto (W-V)/2
\]
is a $\Gamma$-equivariant bijection from directed tree edges
to $\mathcal N$. Reversal negates the normal. For every $N\in\mathcal N$
the vertices $V,W$ are the unique integral observers having readings
$1$ and $-1$, respectively.
\end{prop}
\begin{proof}
Directed edges form one orbit, since the stabilizer of a centre
rotates its four neighbours. At the root the map gives $N_0$ on
edge $A$. For the parity orbits see Panti \cite[Thm.~5.3]{panti}.
We give the descent in our sign convention to show that every
$N$ occurs.

Choose the sign so that $h>0$. For $h\ge3$ the half-turn about
$(2,\operatorname{sgn}x,\operatorname{sgn}y)/\sqrt2$ is a conjugate
of $J$ by a power of $U$. It gives height
$3h-2(|x|+|y|)$. This is below $h$ since $x^2+y^2=h^2+1$ and
positive since $2\sqrt{2(h^2+1)}<3h$. At $h=1$ only the four
rotates of $N_0$ occur, and $JN_0=-N_0$.

For uniqueness it suffices to look at $N_0$. The vectors
\[
 e_+=(1,1,0),\qquad e_-=(1,0,-1),\qquad N_0=(1,1,-1)
\]
form a unimodular basis. The first two are future null vectors
orthogonal to $N_0$ with $\B{e_+}{e_-}=1$. If $m=\B{P}{N_0}$
then $P=v e_++u e_- -mN_0$ with
$u=\B{P}{e_+}$, $v=\B{P}{e_-}$ positive integers for $P\in\Lam$.
The norm equation is $2uv-m^2=1$. For $m=\pm1$ it forces
$u=v=1$, giving $O$ and $JO$. This also proves injectivity.
\end{proof}

The parity restriction matters. The even normal $(0,1,0)$ defines
a wall through $O$. An odd wall contains no integral centre.
Timelike points represent observers, spacelike normals specify
oriented walls, and the null directions give their ideal endpoints.

\paragraph{How the two signs interact.}
At the ordered pair $(O,JO)$ the difference $(JO-O)/2$ is
spacelike, while the normalized sum $(O+JO)/\sqrt8$ is timelike.
Their pairing is zero. More generally the mutually orthogonal
vectors
\[
 C_{VW}=\frac{V+W}{\sqrt8},\qquad N_{VW}=\frac{W-V}{2}
\]
recover the ordered centres by $V=\sqrt2\,C_{VW}-N_{VW}$ and
$W=\sqrt2\,C_{VW}+N_{VW}$. The point $C_{VW}$ lies on the wall and bisects the edge.
The normal $N_{VW}$ specifies its positive side.
\clearpage
\section{What a single reading forgets}\label{sec:fibres}
Fix a wall and vary the observer. Proposition~\ref{prop:dual} lets us
take $N=N_0$. Equivalently one may hold the observer at $O$
and vary the normal, since $\B{gO}{N_0}=\B{O}{g^{-1}N_0}$.
The latter description is unique up to a rotation about $O$ when
the representative $g$ of the observer varies.

The null coordinates of the proof above can be measured directly.

\begin{equation}\label{eq:uv}
 u=\frac{a_0+a_1}{2}=H-X,\qquad
 v=\frac{a_3+a_0}{2}=H+Y .
\end{equation}
Both are positive and $2uv=1+a_0^2$. By parity, all readings of
integral observers are odd.

\begin{proof}[Proof of Theorem~\ref{thm:intro}]
Fix $m=a_0$. By \eqref{eq:uv} the two consecutive sums determine
a factorization $uv=N_m$ into positive integers. The inverse is
\begin{equation}\label{eq:inv}
      P_m(u)=(u+v-m,\ v-m,\ m-u),\qquad v=N_m/u .
\end{equation}
For any positive divisor $u$ the right side has Lorentz square
$2uv-m^2=1$ and height $u+v-m\ge 2\sqrt{N_m}-m>0$.
Theorem~\ref{thm:tree} places it on the orbit. Finally
$\eta=1/u$ and $\xi=1-m/u$ give the point of the stated form.
The construction is inverted by $u=H-X$.
\end{proof}

\noindent\begin{minipage}{\linewidth}
\centering
\begin{minipage}[c]{.47\linewidth}\centering
\begin{tikzpicture}[x=3.020cm,y=3.020cm,line cap=round,line join=round]
\draw[muted] (0,0) circle[radius=1];
\draw[muted,line width=.8pt] (1.000000,0.000000)--(0.984134,-0.000126)--(0.968272,-0.000503)--(0.952418,-0.001133)--(0.936576,-0.002013)--(0.920750,-0.003145)--(0.904944,-0.004528)--(0.889162,-0.006162)--(0.873408,-0.008045)--(0.857685,-0.010179)--(0.841999,-0.012561)--(0.826352,-0.015192)--(0.810749,-0.018071)--(0.795193,-0.021198)--(0.779689,-0.024570)--(0.764241,-0.028188)--(0.748852,-0.032051)--(0.733526,-0.036158)--(0.718267,-0.040507)--(0.703080,-0.045098)--(0.687967,-0.049929)--(0.672932,-0.054999)--(0.657980,-0.060307)--(0.643114,-0.065852)--(0.628338,-0.071632)--(0.613655,-0.077646)--(0.599069,-0.083892)--(0.584585,-0.090368)--(0.570205,-0.097073)--(0.555933,-0.104006)--(0.541773,-0.111165)--(0.527729,-0.118547)--(0.513803,-0.126151)--(0.500000,-0.133975)--(0.486323,-0.142017)--(0.472775,-0.150275)--(0.459359,-0.158746)--(0.446080,-0.167430)--(0.432940,-0.176323)--(0.419943,-0.185424)--(0.407092,-0.194730)--(0.394390,-0.204238)--(0.381841,-0.213947)--(0.369447,-0.223854)--(0.357212,-0.233956)--(0.345139,-0.244250)--(0.333231,-0.254736)--(0.321491,-0.265408)--(0.309921,-0.276266)--(0.298525,-0.287306)--(0.287306,-0.298525)--(0.276266,-0.309921)--(0.265408,-0.321491)--(0.254736,-0.333231)--(0.244250,-0.345139)--(0.233956,-0.357212)--(0.223854,-0.369447)--(0.213947,-0.381841)--(0.204238,-0.394390)--(0.194730,-0.407092)--(0.185424,-0.419943)--(0.176323,-0.432940)--(0.167430,-0.446080)--(0.158746,-0.459359)--(0.150275,-0.472775)--(0.142017,-0.486323)--(0.133975,-0.500000)--(0.126151,-0.513803)--(0.118547,-0.527729)--(0.111165,-0.541773)--(0.104006,-0.555933)--(0.097073,-0.570205)--(0.090368,-0.584585)--(0.083892,-0.599069)--(0.077646,-0.613655)--(0.071632,-0.628338)--(0.065852,-0.643114)--(0.060307,-0.657980)--(0.054999,-0.672932)--(0.049929,-0.687967)--(0.045098,-0.703080)--(0.040507,-0.718267)--(0.036158,-0.733526)--(0.032051,-0.748852)--(0.028188,-0.764241)--(0.024570,-0.779689)--(0.021198,-0.795193)--(0.018071,-0.810749)--(0.015192,-0.826352)--(0.012561,-0.841999)--(0.010179,-0.857685)--(0.008045,-0.873408)--(0.006162,-0.889162)--(0.004528,-0.904944)--(0.003145,-0.920750)--(0.002013,-0.936576)--(0.001133,-0.952418)--(0.000503,-0.968272)--(0.000126,-0.984134)--(0.000000,-1.000000);
\node[font=\small,text=muted,font=\scriptsize] at (0.342306,-0.353525) {$0$};
\draw[sea!75,line width=.8pt] (1.000000,0.000000)--(0.983884,0.015612)--(0.967281,0.030705)--(0.950208,0.045264)--(0.932681,0.059274)--(0.914719,0.072720)--(0.896339,0.085590)--(0.877560,0.097870)--(0.858400,0.109548)--(0.838880,0.120613)--(0.819019,0.131052)--(0.798836,0.140856)--(0.778353,0.150015)--(0.757589,0.158519)--(0.736566,0.166361)--(0.715304,0.173531)--(0.693826,0.180023)--(0.672153,0.185830)--(0.650306,0.190947)--(0.628308,0.195368)--(0.606181,0.199089)--(0.583947,0.202106)--(0.561628,0.204416)--(0.539248,0.206017)--(0.516828,0.206907)--(0.494390,0.207085)--(0.471959,0.206551)--(0.449556,0.205305)--(0.427203,0.203350)--(0.404924,0.200686)--(0.382740,0.197316)--(0.360675,0.193245)--(0.338750,0.188475)--(0.316987,0.183013)--(0.295409,0.176862)--(0.274036,0.170030)--(0.252892,0.162524)--(0.231995,0.154350)--(0.211369,0.145517)--(0.191034,0.136034)--(0.171009,0.125911)--(0.151316,0.115158)--(0.131974,0.103785)--(0.113002,0.091805)--(0.094420,0.079228)--(0.076247,0.066068)--(0.058500,0.052338)--(0.041198,0.038052)--(0.024357,0.023225)--(0.007996,0.007870)--(-0.007870,-0.007996)--(-0.023225,-0.024357)--(-0.038052,-0.041198)--(-0.052338,-0.058500)--(-0.066068,-0.076247)--(-0.079228,-0.094420)--(-0.091805,-0.113002)--(-0.103785,-0.131974)--(-0.115158,-0.151316)--(-0.125911,-0.171009)--(-0.136034,-0.191034)--(-0.145517,-0.211369)--(-0.154350,-0.231995)--(-0.162524,-0.252892)--(-0.170030,-0.274036)--(-0.176862,-0.295409)--(-0.183013,-0.316987)--(-0.188475,-0.338750)--(-0.193245,-0.360675)--(-0.197316,-0.382740)--(-0.200686,-0.404924)--(-0.203350,-0.427203)--(-0.205305,-0.449556)--(-0.206551,-0.471959)--(-0.207085,-0.494390)--(-0.206907,-0.516828)--(-0.206017,-0.539248)--(-0.204416,-0.561628)--(-0.202106,-0.583947)--(-0.199089,-0.606181)--(-0.195368,-0.628308)--(-0.190947,-0.650306)--(-0.185830,-0.672153)--(-0.180023,-0.693826)--(-0.173531,-0.715304)--(-0.166361,-0.736566)--(-0.158519,-0.757589)--(-0.150015,-0.778353)--(-0.140856,-0.798836)--(-0.131052,-0.819019)--(-0.120613,-0.838880)--(-0.109548,-0.858400)--(-0.097870,-0.877560)--(-0.085590,-0.896339)--(-0.072720,-0.914719)--(-0.059274,-0.932681)--(-0.045264,-0.950208)--(-0.030705,-0.967281)--(-0.015612,-0.983884)--(-0.000000,-1.000000);
\node[font=\small,text=sea!75,font=\scriptsize] at (0.047130,-0.062996) {$1$};
\fill[sea!75] (0.000000,0.000000) circle[radius=2.10pt];
\draw[ink,line width=.8pt] (1.000000,0.000000)--(0.989095,0.030605)--(0.976941,0.060736)--(0.963559,0.090343)--(0.948973,0.119374)--(0.933205,0.147782)--(0.916284,0.175518)--(0.898238,0.202535)--(0.879096,0.228788)--(0.858893,0.254232)--(0.837660,0.278824)--(0.815436,0.302524)--(0.792256,0.325290)--(0.768160,0.347085)--(0.743189,0.367871)--(0.717386,0.387613)--(0.690793,0.406279)--(0.663455,0.423836)--(0.635419,0.440255)--(0.606732,0.455508)--(0.577443,0.469570)--(0.547600,0.482417)--(0.517255,0.494026)--(0.486459,0.504379)--(0.455263,0.513457)--(0.423720,0.521247)--(0.391884,0.527733)--(0.359809,0.532906)--(0.327548,0.536757)--(0.295156,0.539279)--(0.262688,0.540468)--(0.230198,0.540321)--(0.197742,0.538840)--(0.165374,0.536027)--(0.133149,0.531886)--(0.101121,0.526425)--(0.069345,0.519652)--(0.037874,0.511579)--(0.006761,0.502220)--(-0.023941,0.491590)--(-0.054181,0.479708)--(-0.083906,0.466594)--(-0.113068,0.452269)--(-0.141616,0.436758)--(-0.169503,0.420087)--(-0.196682,0.402285)--(-0.223106,0.383380)--(-0.248731,0.363406)--(-0.273514,0.342396)--(-0.297412,0.320386)--(-0.320386,0.297412)--(-0.342396,0.273514)--(-0.363406,0.248731)--(-0.383380,0.223106)--(-0.402285,0.196682)--(-0.420087,0.169503)--(-0.436758,0.141616)--(-0.452269,0.113068)--(-0.466594,0.083906)--(-0.479708,0.054181)--(-0.491590,0.023941)--(-0.502220,-0.006761)--(-0.511579,-0.037874)--(-0.519652,-0.069345)--(-0.526425,-0.101121)--(-0.531886,-0.133149)--(-0.536027,-0.165374)--(-0.538840,-0.197742)--(-0.540321,-0.230198)--(-0.540468,-0.262688)--(-0.539279,-0.295156)--(-0.536757,-0.327548)--(-0.532906,-0.359809)--(-0.527733,-0.391884)--(-0.521247,-0.423720)--(-0.513457,-0.455263)--(-0.504379,-0.486459)--(-0.494026,-0.517255)--(-0.482417,-0.547600)--(-0.469570,-0.577443)--(-0.455508,-0.606732)--(-0.440255,-0.635419)--(-0.423836,-0.663455)--(-0.406279,-0.690793)--(-0.387613,-0.717386)--(-0.367871,-0.743189)--(-0.347085,-0.768160)--(-0.325290,-0.792256)--(-0.302524,-0.815436)--(-0.278824,-0.837660)--(-0.254232,-0.858893)--(-0.228788,-0.879096)--(-0.202535,-0.898238)--(-0.175518,-0.916284)--(-0.147782,-0.933205)--(-0.119374,-0.948973)--(-0.090343,-0.963559)--(-0.060736,-0.976941)--(-0.030605,-0.989095)--(-0.000000,-1.000000);
\node[font=\small,text=ink,font=\scriptsize] at (-0.378386,0.355412) {$3$};
\fill[ink] (0.500000,0.500000) circle[radius=2.10pt];
\fill[ink] (-0.500000,-0.500000) circle[radius=2.10pt];
\draw[rust,line width=.8pt] (1.000000,0.000000)--(0.993535,0.039004)--(0.985332,0.077679)--(0.975408,0.115949)--(0.963782,0.153737)--(0.950479,0.190967)--(0.935523,0.227565)--(0.918946,0.263457)--(0.900781,0.298573)--(0.881063,0.332841)--(0.859833,0.366193)--(0.837133,0.398562)--(0.813008,0.429883)--(0.787506,0.460095)--(0.760679,0.489136)--(0.732580,0.516948)--(0.703265,0.543476)--(0.672793,0.568666)--(0.641226,0.592468)--(0.608625,0.614836)--(0.575057,0.635722)--(0.540589,0.655087)--(0.505289,0.672891)--(0.469228,0.689099)--(0.432478,0.703678)--(0.395114,0.716599)--(0.357209,0.727836)--(0.318839,0.737367)--(0.280081,0.745172)--(0.241013,0.751237)--(0.201714,0.755548)--(0.162260,0.758098)--(0.122732,0.758881)--(0.083209,0.757895)--(0.043769,0.755143)--(0.004492,0.750630)--(-0.034545,0.744365)--(-0.073261,0.736361)--(-0.111582,0.726633)--(-0.149429,0.715202)--(-0.186727,0.702089)--(-0.223401,0.687322)--(-0.259378,0.670929)--(-0.294586,0.652944)--(-0.328955,0.633403)--(-0.362415,0.612344)--(-0.394901,0.589810)--(-0.426346,0.565846)--(-0.456688,0.540500)--(-0.485866,0.513822)--(-0.513822,0.485866)--(-0.540500,0.456688)--(-0.565846,0.426346)--(-0.589810,0.394901)--(-0.612344,0.362415)--(-0.633403,0.328955)--(-0.652944,0.294586)--(-0.670929,0.259378)--(-0.687322,0.223401)--(-0.702089,0.186727)--(-0.715202,0.149429)--(-0.726633,0.111582)--(-0.736361,0.073261)--(-0.744365,0.034545)--(-0.750630,-0.004492)--(-0.755143,-0.043769)--(-0.757895,-0.083209)--(-0.758881,-0.122732)--(-0.758098,-0.162260)--(-0.755548,-0.201714)--(-0.751237,-0.241013)--(-0.745172,-0.280081)--(-0.737367,-0.318839)--(-0.727836,-0.357209)--(-0.716599,-0.395114)--(-0.703678,-0.432478)--(-0.689099,-0.469228)--(-0.672891,-0.505289)--(-0.655087,-0.540589)--(-0.635722,-0.575057)--(-0.614836,-0.608625)--(-0.592468,-0.641226)--(-0.568666,-0.672793)--(-0.543476,-0.703265)--(-0.516948,-0.732580)--(-0.489136,-0.760679)--(-0.460095,-0.787506)--(-0.429883,-0.813008)--(-0.398562,-0.837133)--(-0.366193,-0.859833)--(-0.332841,-0.881063)--(-0.298573,-0.900781)--(-0.263457,-0.918946)--(-0.227565,-0.935523)--(-0.190967,-0.950479)--(-0.153737,-0.963782)--(-0.115949,-0.975408)--(-0.077679,-0.985332)--(-0.039004,-0.993535)--(-0.000000,-1.000000);
\node[font=\small,text=rust,font=\scriptsize] at (-0.571822,0.543866) {$7$};
\fill[rust] (0.900000,0.300000) circle[radius=2.10pt];
\fill[rust] (-0.500000,0.500000) circle[radius=2.10pt];
\fill[rust] (-0.300000,-0.900000) circle[radius=2.10pt];
\fill[muted] (1.000000,0.000000) circle[radius=1.40pt];
\fill[muted] (-0.000000,-1.000000) circle[radius=1.40pt];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.50\linewidth}\centering
\small
\begin{tabular}{@{}rrrcr@{}}
\toprule
$m$&$u$&$v$&$(X,Y)$&$H$\\\midrule
$1$&1&1&$(0,0)$&1\\[2pt]
$3$&1&5&$(2,2)$&3\\
$3$&5&1&$(-2,-2)$&3\\[2pt]
$7$&1&25&$(18,6)$&19\\
$7$&5&5&$(-2,2)$&3\\
$7$&25&1&$(-6,-18)$&19\\
\bottomrule
\end{tabular}
\end{minipage}
\captionof{figure}{The levels $0,1,3,7$ in the Poincar\'e disc. They all have
ideal endpoints $1,-i$. Filled points in the open disc give the full
fibres for the three positive levels. On level $7$ the middle point
lies on the reflection axis.}
\label{fig:fibres}
\end{minipage}\par\medskip

\begin{cor}[Multiplicity and height]\label{cor:height}
The fibre sizes are finite and unbounded. Recording both $a_0$ and
$H$ leaves at most two possibilities. A two-point ambiguity is
exactly the reflection
\[
              (H,X,Y)\longmapsto(H,-Y,-X).
\]
A fibre has a fixed point of this reflection if and only if
$m^2-2u^2=-1$ for a positive integer $u$. In that case it has exactly one.
\end{cor}
\begin{proof}
For arbitrarily many distinct odd primes for which $-1$ is a square,
choose one square root of $-1$ modulo each, and take an odd simultaneous
solution $m$ by the Chinese remainder theorem. Such primes can be
generated indefinitely by taking any prime divisor of $(2P)^2+1$,
where $P$ is the product of the primes already chosen. With $k$ primes
the integer $N_m$ has at least $2^k$ divisors. For the height claim,
$u+v=H+m$ and $uv=N_m$ determine the unordered pair.
Interchanging $u,v$ in \eqref{eq:inv} gives the reflection. The
fixed-point equation $u=v$ is precisely the stated Pell equation.
\end{proof}
\clearpage
\subsection{The Pell axis}
This Pell equation also appears in the geometry of words.
The fixed spatial line $Y=-X$ contains the orbit $A^nO$.
On this line write $X=c$, $Y=-c$. By \eqref{eq:mat} the action of
$A$ multiplies $H+c\sqrt2$ by $3+2\sqrt2$. All integral solutions of
$H^2-2c^2=1$, $H>0$, occur this way. Indeed, multiply the positive
unit $H+c\sqrt2$ by a suitable power of $3+2\sqrt2$ to bring it into
$[1,3+2\sqrt2)$. Its reciprocal is its conjugate, so the new positive
integer height is less than $3$. Only height $1$ is possible.
The readings $m=H-2c$ along this axis include $1,7,41,\ldots$ in
one direction from $O$ and $-1,-7,-41,\ldots$ in the other.

\begin{prop}[Sharp separation]\label{prop:sep}
Two distinct vertices with the same reading have pairing at least
$17$. This bound is attained.
\end{prop}
\begin{proof}
Equation~\eqref{eq:distance} on the ray of Theorem~\ref{thm:intro}
gives
\[
 \B{P_m(u)}{P_m(u')}-1
       =N_m\frac{(u-u')^2}{uu'} .
\]
Write $u=dk$, $u'=dl$ with $(k,l)=1$. Then $kl$ divides $N_m$.
Every prime divisor of $N_m$ is odd and admits an element of order
four, namely $m$ modulo that prime. Hence $k,l\equiv1\bmod 4$ and
$|k-l|\ge4$. The right side is at least $16$. Take $m=3$ and
$u,u'=1,5$ for equality.
\end{proof}

Thus the first collision visible at the root realizes the smallest
possible separation of any two vertices with a common value.
The separation is a hyperbolic statement, whereas the count is a
divisor statement. Both follow from the same two neighbouring sums.

\paragraph{What the extra reading supplies.}
On the level $m=7$ the two points at height $19$ have $a_1=2u-7$
equal to $-5$ and $43$. The point at height $3$ has $a_1=3$.
Thus height forgets the order of a factor pair. A directed
measurement restores it. We return to the wall projections in
Section~\ref{sec:foot}.

\paragraph{The two Pell equations.}
For an integral point on $Y=-X$ the formulas give
$u=H-c$ and $m=H-2c$. In the other direction,
\[
              H=2u-m,\qquad c=u-m .
\]
These inverse integral substitutions exchange
$H^2-2c^2=1$ with $m^2-2u^2=-1$. Both equations thus label the same observers. There is
a further geometric meaning to the change of sign. The pair $(m,u)$
itself gives the normal of a neighbouring wall, as we now show.

\paragraph{Testing an observed tuple.}
By \eqref{eq:lift}, a point of the real sheet belongs to $\Lam$
if and only if its first three readings are odd integers.
Two readings locate a real point, but oddness of just those two
does not force integrality. For instance $a_0=1,a_1=5$ gives
$u=3$ and $N_1=1$, so the recovered point fails the divisor test.

\medskip\noindent\begin{minipage}{\linewidth}\centering
{\small\begin{tabular}{@{}lrrrrr@{}}
\toprule
Power $n$ in $A^nO$ & $-2$ & $-1$ & $0$ & $1$ & $2$\\\midrule
Height $H$ & 17 & 3 & 1 & 3 & 17\\
Coordinate $c$ & $-12$ & $-2$ & 0 & 2 & 12\\
Common factor $u=v$ & 29 & 5 & 1 & 1 & 5\\
Reading $m$ & 41 & 7 & 1 & $-1$ & $-7$\\
\bottomrule\end{tabular}}\par
\end{minipage}
\clearpage
\subsection{A fixed translation and the two Lorentz signs}
For a vertex $P=gO$ the neighbour in direction
$A^{-1}$ is $gA^{-1}O$. We ask when the \emph{fixed} translation
$A^{-1}$ takes $P$ to a neighbour. Left multiplication need not
have this property.

\begin{prop}[Displacement and Pell equations]\label{prop:step}
For $P\in\mathcal H$ with $m=a_0(P)$ and $u,v$ from \eqref{eq:uv},
put $R=(A^{-1}-\id)/2$. Then
\begin{equation}\label{eq:defect}
 \cosh d(P,A^{-1}P)=3+(u-v)^2,\qquad
 \B{RP}{RP}=-1-\tfrac12(u-v)^2 .
\end{equation}
For $P\in\Lam$, the points $P,A^{-1}P$ are neighbours precisely
when $P=V_n=A^nO$ for some $n\in\ZZ$. In that case
\[
 R V_n=M_n=(m,-u,u),\qquad R M_n=V_{n-1}.
\]
As $n$ varies, these $M_n$ are exactly the normals $(m,-u,u)$
with $m^2-2u^2=-1$, $m,u\in\ZZ$ and $u>0$.
\end{prop}
\begin{proof}
The matrices in \eqref{eq:mat} and \eqref{eq:AB} give
\[
 RP=\left(m,-\tfrac{u+v}{2},\tfrac{u+v}{2}\right),\qquad
 \B{RP}{RP}=m^2-\tfrac12(u+v)^2 .
\]
Use $2uv=1+m^2$ and expand the square of $A^{-1}P-P$ to get
\eqref{eq:defect}. Theorem~\ref{thm:tree} identifies adjacency with
$u=v$, precisely the integral axis found above.

On the integral plane $L\cap\{Y=-X\}$, identify $(H,c,-c)$ with $H+c\sqrt2$.
The Lorentz square is then the field norm and $R$ acts by
\[
 (1-\sqrt2)(H+c\sqrt2)=(H-2c)-(H-c)\sqrt2=m-u\sqrt2 .
\]
Its multiplier has norm $-1$ and square $3-2\sqrt2$, the multiplier
of $A^{-1}$. Conversely each indicated $(m,u)$ gives the observer
$H=2u-m>0$, $c=u-m$ by the inverse substitution. Finally
$M_n=(V_{n-1}-V_n)/2$ is the normal for $V_n\to V_{n-1}$ by
Proposition~\ref{prop:dual}.
\end{proof}

\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=2.82cm,y=1cm,font=\small,line cap=round]
\draw[muted!75,line width=.65pt](-2.28,0)--(2.28,0);
\foreach \j in {-1,0,1} {
 \fill[sea] (2*\j,0) circle[radius=2.45pt];
 \node[above=1.9pt,text=sea] at (2*\j,0) {$V_{\j}$};
}
\foreach \j in {0,1} {
 \draw[rust,line width=.88pt] (2*\j-1,-.35)--(2*\j-1,.35);
 \draw[ink,line width=.85pt,-{Stealth[length=1.65mm]}] (2*\j-1,0)--(2*\j-1.50,0);
 \draw[draw=rust,fill=white,line width=.8pt] (2*\j-1,0) circle[radius=2.1pt];
 \node[text=ink,above=1.7pt] at (2*\j-1.30,0) {$M_{\j}$};
 \node[below=1.2pt,text=rust] at (2*\j-1,-.35){$Z_{\j}$};
}
\foreach \j/\tag in {-2/{-D_0},0/{0},2/{D_0}} {
 \node[below=1.2pt,text=muted] at (\j,-.35){$\tag$};
}
\end{tikzpicture}\par
\small\raggedright
Along the axis in arclength, the wall meets the line at
$Z_n=(V_{n-1}+V_n)/\sqrt8$, halfway between the two centres.
The arrow is the unit tangent $M_n$ there. In particular
$M_1=-N_0$ because the indicated edge points back to the root.
\end{minipage}

\paragraph{A reading in two roles.}
For $V_{-1}=(3,-2,2)$ the reading at the fixed wall is $7$.
The edge to $V_{-2}=(17,-12,12)$ gives $M_{-1}=(7,-5,5)$.
In general $\B{V_n}{N_0}=\B{O}{M_n}$. Multiplication by
$1-\sqrt2$ exchanges the two signs on the axis plane. It does
not act as an isometry of the hyperbolic plane.

\begin{cor}[A gap off the axis]\label{cor:off}
For an integral observer put $q=\cosh d(P,A^{-1}P)$.
Either $q=3$ or $q\ge19$, with equality in the latter bound
at both vertices of reading $3$. The pair $(m,q)$ determines
$P$ up to the reflection of Corollary~\ref{cor:height}.
\end{cor}
\begin{proof}
Every divisor of $N_m$ is $1$ modulo four by the prime argument
in Proposition~\ref{prop:sep}. Thus $u-v$ is a multiple of four,
and $\{1,5\}$ realizes the smallest nonzero difference in absolute
value. Finally $|u-v|=\sqrt{q-3}$ and
$u+v=\sqrt{q-3+2(1+m^2)}$ recover the unordered pair.
\end{proof}
\clearpage
\section{The arithmetic field along the edges}
\label{sec:edge}

The identity $|\nabla a|^2=1+a^2$ has an exact companion on the
tree. It uses all four outgoing edges, even at a point where none of
them follows the gradient. Write $Q\sim P$ for adjacency and
$m=a_0(P)$.

\begin{prop}[Two local identities]\label{prop:local}
At every integral vertex,
\begin{equation}\label{eq:moments}
 \frac14\sum_{Q\sim P}a_0(Q)=3m,\qquad
 \frac1{16}\sum_{Q\sim P}\big(a_0(Q)-3m\big)^2=1+m^2 .
\end{equation}
\end{prop}
\begin{proof}
Choose $g$ with $gO=P$. The linear form $a_0\circ g$ is
$mH+bX+cY$. Since $a_0$ has dual Lorentz square $-1$, so does its
pullback. Thus $b^2+c^2=1+m^2$. On the four neighbours of $O$ the
values are $3m+2(\pm b\pm c)$ with signs chosen independently. Their
first and second centred sums give \eqref{eq:moments}.
\end{proof}

In particular the neighbour average of $a_0$ is prescribed by its
central value. The second identity recovers the squared gradient in
the surrounding plane. The subtraction of $3m$ is essential. An
individual edge need not give the full rate of change.

\begin{theorem}[Characteristic edges]\label{thm:character}
Call an edge characteristic if its two readings $m,m'$ satisfy
$|\arsh m'-\arsh m|=\arch 3$. The characteristic edges form exactly
the straight line of vertices $A^nO$, $n\in\ZZ$. In a given fibre
these edges meet precisely the vertex with $u=v$, if it exists.
\end{theorem}

\begin{proof}
At $P$ the equality in the definition is equivalent to
\[
                 m'=3m\pm\sqrt8\sqrt{1+m^2}.
\]
By the proof of Proposition~\ref{prop:local} this requires
$|b|=|c|$. Whenever it holds there are exactly two characteristic
edges at $P$, on opposite spatial diagonals in the frame of $g$.
They lie on one geodesic. Thus every component continues in both
directions along a straight line.

If $|m|\ge3$, one of the two neighbours on this line has absolute
reading
\[
       0<3|m|-\sqrt{8(1+m^2)}<|m|,
\]
where the first inequality uses $m^2>8$. Descending in positive odd
integers reaches $|m|=1$. The fibre formula gives just $O$ and $JO$
at these two levels. They share a characteristic edge, so there is
only one component. It is the diagonal through them, whose integral
points were identified above as $A^nO$. Finally the two half-sums
$u,v$ in \eqref{eq:uv} agree exactly on $Y=-X$.
\end{proof}

For example, at the three vertices with $m=7$ the squared gradient
is $50$ in every case. Only the central divisor $5$ puts it along a
tree edge. At that vertex the two characteristic neighbours have
readings $1$ and $41$. Insisting that all edges attain the one-dimensional
bound would exclude this field, although it solves the two-dimensional
eikonal equation.

\begin{prop}[Recovering an unknown step]\label{prop:star}
Take four points at a common distance $d>0$ from a centre on two
perpendicular geodesics, one on each half-line. Their readings
determine both $d$ and the central reading $m$, even without labels.
\end{prop}
\begin{proof}
Write $c=\cosh d$, let $M$ be the mean of the four readings $b_j$,
and put $V=\tfrac12\sum_j(b_j-M)^2$. In a unit tangent frame at the
centre the readings are $cm\pm\sinh(d)\,b$ and $cm\pm\sinh(d)\,e$,
where $b^2+e^2=1+m^2$ by the dual norm. Hence
\[
 M=cm,\qquad V=(t-1)(1+M^2/t),\qquad t=c^2 .
\]
The right side has derivative $1+M^2/t^2>0$ for $t\ge1$. Thus $t$
and $m=M/\sqrt t$ are determined. For \eqref{eq:four} one obtains
$M=3$, $V=16$, $t=9$.
\end{proof}
\clearpage
\section{What the two drawings remember}\label{sec:boundary}
\subsection{Dyadic steps and a conformal square}
Different finite words give different $D(g)$. At the first
disagreement the two steps have $\ell^1$ separation twice their
common length. Each finite tail has norm smaller than that length.
The same bound separates a proper extension from its prefix.
Infinite words have limits $D_\infty(\alpha)$ by absolute convergence.
Here the dependence on order comes from the weights $2^{1-j}$.

How closely can the dyadic drawing model the hyperbolic metric?
For the Manhattan depth $L_1(z)=\areg_1(z,\CC\setminus\Omega)$,
consider $ds_L=|\dd z|/L_1$. Each smooth piece with
$L_1=c\pm x\pm y$ has curvature $L_1\Delta L_1-|\nabla L_1|^2=-2$.
In the triangle $y>0$, $|x|+y<1/2$ the exact depth of the whole
domain is $1-|x|-y$ \cite[\S7.1 and Prop.~7.3]{ideal}.
The curvature measure there has a singular part,
\begin{equation}\label{eq:ridge}
  \Delta\log L_1
   =-\frac{2}{L_1^2}\,\dd x\,\dd y
     -\frac{2}{1-y}\,\delta_0(\dd x)\,\dd y .
\end{equation}
Indeed $\partial_x\log L_1$ jumps from $1/(1-y)$ to $-1/(1-y)$.
The singular term survives a constant rescaling.

The Schwarz--Christoffel formula \cite{sc} gives the square chart
\[
 K_+=\int_0^1\frac{\dd t}{\sqrt{1+t^4}},\qquad
 \mathcal S(w)=K_+^{-1}\int_0^w\frac{\dd z}{\sqrt{1+z^4}},\qquad \mathcal S'(0)>0.
\]
The four simple roots of $1+z^4$ correspond to interior angles
$\pi/2$. Quarter-turn symmetry and $\mathcal S(1)=1$ fix the image as
$(-1,1)^2$. Its metric in the coordinate $Z=\mathcal S(w)$ is
\[
      \frac{4|\dd Z|^2}{(1-|w|^2)^2 |\mathcal S'(w)|^2}.
\]
The ideal vertices of the central cell map to the side midpoints.
The four straight branches from $O$ tend to the corners. This gives
the filled square in Figure~\ref{fig:squares}.
\subsection{Two pairs of ends}
Let $K(g)=p(g\eps)$ in the Klein disc. Consider the closures of
the two vertex images $D(G)$ and $K(G)$ in their ambient
Euclidean planes.
\begin{theorem}[Failure of continuous extension]\label{thm:ends}
Neither of the word-preserving bijections between the two vertex
images extends continuously to their closures.
\end{theorem}
\begin{proof}
In the dyadic picture, $AB^n$ and $BA^n$ both tend to $1+i$.
In the spatial orthonormal basis
$e_A=(1,-1)/\sqrt2$, $e_B=(1,1)/\sqrt2$, the transformations $A,B$
are boosts along the respective axes, with diagonal entry $3$ and
off-diagonal entry $\sqrt8$ in the corresponding time-axis block.
This follows by multiplying \eqref{eq:mat}.
The rays $B^nO$ and $A^nO$ approach the projective null vectors
$(1,0,1)$ and $(1,1,0)$ in these coordinates. Applying the first
letters, the Klein limits of $AB^n$ and $BA^n$ are respectively
\[
         (\sqrt8/3,1/3),\qquad (1/3,\sqrt8/3).
\]
They are distinct.

Conversely put $C=ABA^{-1}B^{-1}$. By \eqref{eq:comm},
$C^{\pm n}\eps=\eps\pm4n\sqrt2$. Both sequences have $w$ and
$K$ tending to $1$ in the original complex coordinates. Their
dyadic limits are the two landings of \cite[\S8]{ideal},
\[
    \frac{1+i/2-1/4-i/8}{1-1/16}=\frac45+\frac25i,
    \qquad
    \frac{i+1/2-i/4-1/8}{1-1/16}=\frac25+\frac45i .
\]
Continuity in either direction would force the respective distinct
limits to coincide.
\end{proof}
\clearpage
\subsection{Joint recovery and the sharp prefix bound}
Let $[v]$ be the cylinder of infinite words beginning with $v$.
Write $C^{\pm\infty}$ for the infinite repetitions of $C^{\pm1}$.
Finite words act by concatenation and reduction.

\begin{theorem}[Joint recovery]\label{thm:joint}
The Klein limits $K_\infty(\alpha)=\lim_n K(\alpha|n)$ define a
continuous surjection $\End\to\partial\Disk$. In Euclidean chord distance,
\begin{equation}\label{eq:prefix}
 \max_{|v|=n}\operatorname{diam}K_\infty([v])
  =\frac{2}{\sqrt{1+(2n-1)^2}}\qquad(n\ge1).
\end{equation}
The nonsingleton fibres are exactly $\{gC^{+\infty},gC^{-\infty}\}$
for $g\in G$. The pair $(D_\infty,K_\infty)$ embeds $\End$.
The closure of the paired vertices $(D(g),K(g))$ is the vertex set
of the tree compactified by its ends.
\end{theorem}
\begin{proof}
A step away from the root selects the closed ideal arc of the far
half-plane. The first four arcs cover the circle. At each further
step the three forward sides subdivide the incoming arc into three
closed arcs with disjoint interiors.

Let $N_j=(h_j,x_j,y_j)$ be the unit normal of the $j$th directed edge.
In the frame of the intervening tile, $N_{j+1}-N_j$ is the sum of the
two distinct outward normals of the returning and departing sides.
This sum has time coordinate $2$ and spatial length $0$ or $2$.
The change of frame preserves both the future cone and $2\ZZ^3$.
Hence $h_{j+1}\ge h_j+2$ and $h_j\ge2j-1$, as $h_1=1$.

The chord midpoint $M$ has norm $h_j/\sqrt{1+h_j^2}$.
Throughout the closed far cap, $Z\cdot M\ge|M|^2$, so
$|Z-M|^2\le1-|M|^2$. Its diameter is the chord length
$2/\sqrt{1+h_j^2}$. Nested caps give the limit and continuity.
Following subarcs through any prescribed point shows that every
cylinder maps onto its whole arc, endpoints included.

For $v_j=C^{+\infty}|j$, one has $v_j\eps=\eps+j\sqrt2$.
Check $j=0,1,2,3$ by \eqref{eq:AB}, then use $C=T^4$. Hence
$v_jO=(1+2j^2,2j^2,-2j)$ and $N_j=(2j-1,2j-1,-1)$.
This proves equality in \eqref{eq:prefix} at every depth.

At most $|g|$ initial letters cancel under $g$, so continuity of the
projective action gives $K_\infty(g\alpha)=gK_\infty(\alpha)$.
If a point has several addresses, take the earliest split among
\emph{all} of them. Only two arcs meet there, and each has just one
continuation retaining that endpoint. Removing the common prefix $v$
takes the point to an axis direction. At $1$ the two words are
$C^{\pm\infty}$ by Theorem~\ref{thm:ends}. Cycling the letters
rotates by $i$ and sends $C$ to $A^{-1}CA$. Thus each pair is a
translate of the pair over $1$. Conversely every translate gives
such a pair by equivariance.

After removal of $v$ the dyadic limits are a common rotation of
$(4+2i)/5$ and $(2+4i)/5$. Restoring this actual prefix entails
no cancellation, so the landings are $2^{-|v|}2\sqrt2/5$ apart.
This proves joint injectivity. An arbitrary translating word may
require cancellation before the dyadic formula applies.

Finite words are distinguished by $K$ in the open disc. Padding them
indefinitely with a terminal symbol realizes finite and infinite
reduced words as a closed subset of a compact product of finite alphabets.
The cap and tail bounds give continuity there. Compactness and density
of finite words give the asserted closure.
\end{proof}

For the classical circle quotient see \cite[Thm.~6.1]{cashen} and
\cite[Thm.~1.3 and Rem.~1.4]{manning}. To decode $(z,\xi)$, the
first arc selects $s$ unless $\xi=i^k$. Then $(-i)^kz$ is $(4+2i)/5$
or $(2+4i)/5$, selecting the $k$th rotate of $A$ or $B$ respectively.
Repeat with $(2(z-\delta(s)),s^{-1}\xi)$.
\clearpage
\subsection{Prime ends and rational null directions}
Write $\WE=\iota(\End)$. A gap is a component of $\PE\setminus\WE$.
By \cite[Thm.~8.1]{ideal}, the gaps are indexed by $g\langle C\rangle$,
with endpoints $\iota(gC^{-\infty})$ and $\iota(gC^{+\infty})$.
On each \emph{closed} gap $\ell$ is a homeomorphism onto a plane arc.
Call a point of the Klein circle rational if its two real coordinates
are rational.

\begin{cor}[Separating prime ends]\label{cor:circle}
There is a unique continuous surjection $\kappa:\PE\to\partial\Disk$
which is constant on every closed gap and satisfies
$\kappa\circ\iota=K_\infty$. Its nonsingleton fibres are exactly
the closed gaps, one over each rational point. The map
\[
    (\ell,\kappa):\PE\longrightarrow E_\Omega\times\partial\Disk
\]
is a topological embedding. For each $p\in E_\Omega$ the number
of distinct Klein points above $p$ is the number of connected
components of $E_\Omega\setminus\{p\}$.
\end{cor}
\begin{proof}
The construction after \cite[Thm.~8.1]{ideal} gives a
circle quotient $\tau$ collapsing exactly the closed gaps. Its
restriction to $\WE$ is onto. By Theorem~\ref{thm:joint} the maps
$\tau\circ\iota$ and $K_\infty$ have the same fibres. Both are
continuous surjections from a compact space to a Hausdorff space,
hence quotient maps. There is a unique homeomorphism $h$ of their
target circles with $h\circ\tau\circ\iota=K_\infty$. Thus
$\kappa=h\circ\tau$ has precisely the required fibres. Constancy
on closed gaps forces its values everywhere since their endpoints
are word ends.

The value on the gap of $g\langle C\rangle$ is $g\cdot1$, hence
rational by integrality. Conversely, lift a rational point to a
primitive future null vector $P=(b,x,y)$. If $xy\ne0$, take the
letter $S$ for which $SO=(3,2\operatorname{sgn}x,2\operatorname{sgn}y)$.
The primitive vector $S^{-1}P$ has height
\[
  \B{P}{SO}=3b-2(|x|+|y|)\in(0,b),
\]
since $b<|x|+|y|\le\sqrt2\,b$. Descent stays in $G$ and ends on a
coordinate axis at height one. The four directions $1,i,-1,-i$
are the images of $1$ under $1_G,A^{-1},B^{-1}A^{-1},B^{-1}$
respectively. This proves the rational classification.

The landing map is injective on each closed gap. Hence $(\ell,\kappa)$
is injective and compactness gives the embedding. In particular
$\#\kappa(\ell^{-1}(p))=\#\ell^{-1}(p)$. The complement formula
\cite[Thm.~6.1]{ideal} gives the last assertion.
\end{proof}

\paragraph{One slit, three directions.}
In square coordinates $(1+i)p_* = i$ for $p_*=(1+i)/2$. Deleting
this vertex leaves one component in the unit grid of the boundary
and three at mesh $1/2$ \cite[Thm.~6.2]{ideal}. The approach through
the root belongs to the gap of $\langle C\rangle$, so $\xi_0=1$
\cite[\S\S8, 11]{ideal}. The two words in Figure~\ref{fig:directions}
give distinct irrational points since neither has a commutator tail.

\par\smallskip\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round,
  go/.style={-{Stealth[length=4.0pt,width=3.5pt]},line width=.85pt}]
\begin{scope}[x=2.32cm,y=2.32cm]
 \fill[pale] (0,0)--(1,0)--(0,1)--cycle;
 \draw[muted!55,densely dashed] (0,1)--(1,0);
 \draw[muted,line width=1.15pt] (.5,.5)--(1,1);
 \draw[go,ink] (0,0)--(.456,.456);
 \draw[go,sea] (0,0)--(1,0)--(1,.5)--(.553,.5);
 \draw[go,rust] (0,0)--(0,1)--(.5,1)--(.5,.553);
 \foreach \x/\y in {0/0,1/0,1/.5,0/1,.5/1}
    \fill[ink] (\x,\y) circle[radius=1.1pt];
 \fill[ink] (.5,.5) circle[radius=1.6pt];
 \node[anchor=south east,inner sep=1.6pt] at (.5,.5) {$p_*$};
 \node[anchor=north] at (0,0) {$0$};
 \node[anchor=north] at (1,0) {$1$};
 \node[anchor=east] at (0,1) {$i$};
 \node[anchor=west] at (1,1) {$1+i$};
 \node[ink] at (.406,.18) {$\eta_0$};
 \node[sea,anchor=north] at (.81,.50) {$\eta_1$};
 \node[rust,anchor=west] at (.5,.80) {$\eta_2$};
\end{scope}
\begin{scope}[shift={(4.25,1.16)}]
 \foreach \y/\c/\j in {.68/rust/2,0/ink/0,-.68/sea/1}{
    \node[\c] at (0,\y) {$\eta_{\j}$};
    \draw[\c,go] (2.98,\y)--(3.68,\y);
    \node[\c,anchor=west] at (3.76,\y) {$\xi_{\j}$};
 }
 \node at (1.62,0) {root approach};
 \node at (1.62,.68) {$BA(B^{-1})^\infty$};
 \node at (1.62,-.68) {$AB(A^{-1})^\infty$};
\end{scope}
\begin{scope}[shift={(10.13,1.16)},x=2.10cm,y=2.10cm]
 \pgfmathsetmacro{\xx}{(4*sqrt(8)-3)/(sqrt(2)*(9-sqrt(8)))}
 \pgfmathsetmacro{\yy}{(2*sqrt(8)-3)/(sqrt(2)*(9-sqrt(8)))}
 \draw[muted,line width=.8pt] (-35:1) arc (-35:35:1);
 \foreach \y/\x/\c/\j in {\yy/\xx/rust/2,-\yy/\xx/sea/1,0/1/ink/0}{
    \draw[\c,line width=.85pt] (0,0)--(\x,\y);
    \fill[\c] (\x,\y) circle[radius=1.7pt];
    \node[\c,anchor=west] at (\x,\y) {$\xi_{\j}$};
 }
 \fill[ink] (0,0) circle[radius=1.2pt];
 \node[anchor=east] at (0,0) {$O$};
\end{scope}
\end{tikzpicture}\par\captionof{figure}{Three prime ends $\eta_j$ land at $p_*$, with distinct $\xi_j=\kappa(\eta_j)$.
The left panel shows the approaches and the omitted segment in grey.
The right panel shows the corresponding radii in the Klein disc.}\label{fig:directions}\end{minipage}\par\medskip

\paragraph{Two distributions.}
Normalized angular measure on $\PE$ based at $0$ gives $\WE$ mass
zero \cite[Thm.~9.1]{ideal}. Its image under $\kappa$ assigns to
each rational point the normalized length of its gap. These atoms
have total mass one. Uniform choices among allowed letters give them
total mass zero, since their word addresses form a countable set.
\clearpage
\subsection{When a rational direction first appears}\label{sec:first}
At level $n$ the arcs $K_\infty([v])$, $|v|=n$, partition the
Klein circle up to common endpoints. A rational point $\xi=(x+iy)/b$
has a unique primitive future null lift $(b,x,y)$. Write $b(\xi)=b$
for its height and $d(\xi)$ for the first level at which it is an endpoint.
By Corollary~\ref{cor:circle} and Theorem~\ref{thm:joint}, every rational
point has two addresses, so their first split gives such a level.

\begin{prop}[First appearance]\label{prop:first}
For each $n\ge1$, the least height of a rational direction first
appearing at level $n$ is
\begin{equation}\label{eq:first}
         \min_{d(\xi)=n} b(\xi)=1+2n(n-1).
\end{equation}
Consequently a point of height $b$ is an endpoint by level
$\lfloor(1+\sqrt{2b-1})/2\rfloor$.
\end{prop}
\begin{proof}
For a level-$n$ arc let $L,R$ be the primitive null lifts of its
endpoints, in counterclockwise order, and $N$ the directed normal.
Write $l,r,h$ for their heights. The near tile has centre $P=L+R-N$
and its other vertices lift to $2P-L,2P-R$. Indeed these identities
hold at the root and the integral frame changes preserve primitivity.
Each of the other lifts pairs to $2$ with $N$. Reflection adds $4N$,
so the new interior vertices in order from $L$ to $R$ are
\[
      L'=2L+R+2N,\qquad R'=L+2R+2N .
\]
Since $\B{L}{R}=1$ in the root frame and hence in every frame,
$\B{L}{L'}=\B{R}{R'}=1$. Both new lifts are therefore primitive.

For each of the three child arcs the endpoint height sum increases
by at least $2\min(l,r)+2h\ge4n$, using $h\ge2n-1$.
The initial sum is $2$, so $l+r\ge2+2n(n-1)$. Each interior
vertex newly appearing at level $n+1$ has height at least
$l+r+1+2h\ge1+2n(n+1)$.

At level one all heights are one. Along $C^{+\infty}$ one endpoint
stays at $1$, and the other, with $h=2n-1$, is
\[
      \xi_n=\frac{h^2-1-2hi}{h^2+1}.
\]
Indeed the chord has equation $h\Re p-\Im p=h$ in the Klein plane.
The other endpoint changes at each subdivision and lies strictly
inside the preceding arc for $n>1$. Its lift
$((h^2+1)/2,(h^2-1)/2,-h)$ is primitive since the first two
entries differ by one. Its height attains \eqref{eq:first}.
\end{proof}

\par\smallskip\noindent\begin{minipage}{\linewidth}\centering
\begin{minipage}[c]{.415\linewidth}\centering
\begin{tikzpicture}[x=4.03cm,y=4.03cm,font=\footnotesize,line cap=round,line join=round]
\fill[pale] (0,-1) arc[start angle=-90,end angle=0,radius=1] --cycle;
\draw[muted!65,thin] (0,-1)--(0,0)--(1,0);
\draw[ink,line width=.8pt] (0,-1) arc[start angle=-90,end angle=0,radius=1];
\node[anchor=south east,text=muted,inner sep=1.6pt] at (0,0) {$O$};
\fill[muted] (0,0) circle[radius=1pt];
\draw[muted,line width=.94pt] (1,0)--(0.00000000000,-1.00000000000);
\fill[muted] (0.00000000000,-1.00000000000) circle[radius=1.75pt];
\node[text=muted,anchor=north,inner sep=2.5pt] at (0.00000000000,-1.00000000000) {$\xi_1=-i$};
\draw[sea,line width=.94pt] (1,0)--(0.80000000000,-0.60000000000);
\fill[sea] (0.80000000000,-0.60000000000) circle[radius=1.75pt];
\node[text=sea,anchor=north west,inner sep=2.5pt] at (0.80000000000,-0.60000000000) {$\xi_2$};
\draw[ink,line width=.94pt] (1,0)--(0.92307692308,-0.38461538462);
\fill[ink] (0.92307692308,-0.38461538462) circle[radius=1.75pt];
\node[text=ink,anchor=west,inner sep=2.5pt] at (0.92307692308,-0.38461538462) {$\xi_3$};
\draw[rust,line width=.94pt] (1,0)--(0.96000000000,-0.28000000000);
\fill[rust] (0.96000000000,-0.28000000000) circle[radius=1.75pt];
\node[text=rust,anchor=south west,inner sep=2.5pt] at (0.96000000000,-0.28000000000) {$\xi_4$};
\fill[ink] (1,0) circle[radius=1.8pt];
\node[anchor=south,inner sep=2pt] at (1,0) {$1$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}\centering
{\small\sffamily\bfseries\color{ink}Four successive prefixes of $C^{+\infty}$}\par\medskip
\small\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}cccc@{}}
\toprule
$n$ & $h_n$ & $b(\xi_n)$ & $|1-\xi_n|$\\
\midrule
\textcolor{muted}{$1$} & $1$ & $1$ & $\sqrt2$\\[1.5pt]
\textcolor{sea}{$2$} & $3$ & $5$ & $\sqrt{2/5}$\\[1.5pt]
\textcolor{ink}{$3$} & $5$ & $13$ & $\sqrt{2/13}$\\[1.5pt]
\textcolor{rust}{$4$} & $7$ & $25$ & $\sqrt2/5$\\[1.5pt]
\bottomrule
\end{tabular}\par\medskip
{\footnotesize\color{muted}Height is integral. Length is Euclidean.}
\end{minipage}\par\captionof{figure}{Along the commutator ray the arcs share the endpoint $1$.
The other endpoint $\xi_n$ has the least possible new height at level
$n$, while the chord has the greatest possible length at that level.}\label{fig:caps}\end{minipage}\par\medskip

Thus the same ray realizes both bounds. The dyadic tail shrinks
geometrically, while the largest Klein diameter in \eqref{eq:prefix}
decays only as $1/n$.
\clearpage
\section{Depth and the remaining displacement}\label{sec:depth}
The quotient in Corollary~\ref{cor:circle} records how the two ideal
circles differ. The same commutator that labels a collapsed arc
also gives a quantitative test of the two metrics in the interior.

\paragraph{The scale of a continuation.}
Put $S_g=\{z:\norm{z-D(g)}_1\le2r_g\}$. In square coordinates
$T_{\rm sq}z=(1+i)z$ the norm becomes the supremum norm, and
the four possible next tiles divide $S_g$ into quadrants before
reduction. The open blocks form a simply connected union, and
$E_\Omega=D_\infty(\End)$ \cite[Lemma~2.1 and Prop.~2.2]{ideal}.
For the full domain, \cite[Prop.~7.3 and \S7.2]{ideal} gives
\[
  L_1(z)=\max_{g\in G}\big(r_g-\norm{z-D(g)}_1\big)_+
        \quad (z\in\Omega),\qquad t_+=\max(t,0).
\]
In particular, for the cylinder $[g]$,
\begin{equation}\label{eq:tail}
 \min_{\alpha\in[g]}\norm{D_\infty(\alpha)-D(g)}_1=L_1(D(g))=r_g,
 \qquad
 \max_{\alpha\in[g]}\norm{D_\infty(\alpha)-D(g)}_1=2r_g .
\end{equation}
Every landing from $[g]$ lies in $S_g\setminus Q_g$. The midpoint of
an exposed side away from the parent realizes the minimum, and
repeating a permitted letter realizes the maximum. Thus it is the
\emph{remaining} displacement whose negative logarithm agrees with
$|g|\log 2$ to within $\log 2$ on every continuation.

\paragraph{Lengths.}
In the drawing, the straight segment from $D(g)$ to $D(gs)$ for a
child $gs$ has depth $r_g\max(1-t,t-1/2)$ at fraction $t$.
Its length in $ds_L$ is
\[
 \int_0^{3/4}\frac{\dd t}{1-t}+\int_{3/4}^1\frac{\dd t}{t-1/2}
   =3\log 2 .
\]
In the tiling the distance between consecutive centres is $D_0=\arch 3$.
For the complete conformal metric $ds_\Omega=\lambda_\Omega|\dd z|$
of curvature $-1$, even the distances between successive centres
on the ray $A^n$ strictly decrease \cite[Thm.~7.2]{ideal}.
The singular measure in \eqref{eq:ridge} also excludes a constant
rescaling of $ds_L$ to $ds_\Omega$.

\paragraph{A large-scale test.}
Put $b(z)=\areg_2(z,\partial\Omega)$. The disc of radius $b(z)$ about
$z$ lies in $\Omega$, so monotonicity gives the upper bound below.
For a Riemann map from the disc sending $0$ to $z$, the derivative
has modulus $2/\lambda_\Omega(z)$. Koebe's quarter theorem gives
$b(z)\ge1/(2\lambda_\Omega(z))$. Thus \cite[Thms.~8.2 and 8.6]{bm}
\[
 \frac{1}{2b}\le\lambda_\Omega\le\frac{2}{b},\qquad
 b\le L_1\le\sqrt2 b,\qquad
 \tfrac12 ds_L\le ds_\Omega\le 2\sqrt2\,ds_L .
\]
As $b$ is $1$-Lipschitz, integration gives
$\dD(0,z)\ge\tfrac12\log(b(0)/b(z))$. Equation~\eqref{eq:tail} gives
$b(0)\ge1/\sqrt2$ and $b(D(g))\le2^{-|g|}$. Summing lengths along
the ancestors also gives $\dD(0,D(g))\le6\sqrt2\,|g|\log 2$.
In particular, for $n\ge1$,
\[
 \dD(0,D(C^n))\ge\tfrac12(4n-\tfrac12)\log 2,\qquad
 d_g(\eps,C^n\eps)=2\arsh(4n).
\]
The second identity follows from \eqref{eq:comm} and \eqref{eq:distance}.
Thus the word correspondence from dyadic centres to the Hecke orbit
fails to be a quasi-isometry in the ambient hyperbolic metrics.

\paragraph{Which identification fails?}
The vertex map from the word tree to $\Omega$ with its intrinsic metric is
quasi-isometric \cite[Thm.~7.1]{ideal}. In the tiling the orbit
$\{C^n\eps\}$ lies on a horocycle. A path through the intervening tile
centres has length $4nD_0$ but a geodesic joining its endpoints has
length only $2\arsh(4n)$. This explains why a common labelling by a
tree does not impose a common ambient distance.
\clearpage
\section{Three readings that no isometry can match}\label{sec:cal}
Can an isometry preserve the readings of the following triple?
\[
 z_-=-1,\quad z_0=0,\quad z_+=1,\qquad
 (m_-,m_0,m_+)=(7,1,-1).
\]
Here $m_j$ are the Hecke readings at $A^{-1}O,O,AO$.
Conjugation and negation preserve $\Omega$. A Riemann map to the
disc fixing zero with positive derivative therefore respects both
symmetries by uniqueness. The three points lie on one geodesic,
with $z_0$ the midpoint. Write $d_*=\dD(0,1)$ and $c_*=\cosh d_*$.

\begin{lemma}[The first step and its reading]\label{lem:slit}
With $t_*=\tanh(d_*/2)$ we have
\[
     t_*^4>\frac{4-\sqrt3}{4+\sqrt3}>\frac{3-\sqrt5}{2},
     \qquad c_*>2+\sqrt5,\qquad d_*>3\log 2>D_0 .
\]
If an isometry sends $0$ to $\eps$ and the forward tangent at $0$
to the direction of $A$, its readings on the triple are
\[
       c_*+\sqrt2\,s_*,\quad 1,\quad c_*-\sqrt2\,s_*,
       \qquad s_*=\sinh d_* .
\]
\end{lemma}
\begin{proof}
The omitted rays $i^jt(1+i)$, $t\ge1/2$, of \cite[\S7.2]{ideal}
and $|z|<2$ imply that $z^4$ avoids $(-\infty,-1/4]\cup[16,\infty)$.
The remaining slit plane maps conformally onto $\Disk$ by
\[
 Q(w)=\frac{1+4w}{1-w/16},\qquad
 \Psi(w)=\frac{\sqrt{Q(w)}-1}{\sqrt{Q(w)}+1}.
\]
Indeed $Q$ takes it onto the plane cut along the nonpositive real
axis. Use the principal square root. Let $F:\Disk\to\Omega$ be the
Riemann map fixing zero with $F'(0)>0$. Then $G_0(w)=\Psi(F(w)^4)$ has a zero of
order four at zero. It omits $\Psi((3/2+i)^4)$, since this fourth
power is nonreal and all four roots lie outside $\norm z_1<2$.
Four applications of Schwarz's lemma give $|G_0(w)|\le|w|^4$.
Equality away from zero would force $G_0(w)=e^{i\theta}w^4$,
contrary to the omitted value. At $w=F^{-1}(1)$ we have $|w|=t_*$,
so $t_*^4>\Psi(1)=(4-\sqrt3)/(4+\sqrt3)$. By squaring,
$\Psi(1)>39/100>(3-\sqrt5)/2$. Consequently
$c_*=(1+t_*^2)/(1-t_*^2)>2+\sqrt5>65/16=\cosh(3\log 2)>3$.

For the frame assertion evaluate $H-X+Y$ on
$O\cosh t+(0,1,-1)\sinh t/\sqrt2$ at $t=-d_*,0,d_*$.
\end{proof}

\par\smallskip\noindent\begin{minipage}{\linewidth}\centering
\begin{minipage}[c]{.456\linewidth}\centering
\begin{tikzpicture}[x=1.48cm,y=1.48cm,line join=round,line cap=round,font=\small]
\draw[muted!85,densely dashed,line width=.55pt] (0,0) circle[radius=2];
\draw[muted!60,line width=.45pt] (2,0)--(0,2)--(-2,0)--(0,-2)--cycle;
\input{blocks.tex}
\foreach \sx/\sy in {1/1,-1/1,-1/-1,1/-1}{
 \draw[rust,line width=.96pt,-{Stealth[length=1.5mm]}] ({.5*\sx},{.5*\sy})--({1.515*\sx},{1.515*\sy});
 \fill[rust] ({.5*\sx},{.5*\sy}) circle[radius=1.5pt];
}
\draw[ink,line width=.8pt](-1,0)--(1,0);
\foreach \x/\tag/\val in {-1/A^{-1}/7,0/1_G/1,1/A/-1}{
 \fill[ink] (\x,0) circle[radius=1.95pt];
 \node[above=1.2pt,text=ink,inner sep=2pt] at (\x,0) {$\tag$};
 \node[below=1.5pt,text=sea,font=\bfseries\small,inner sep=2pt] at (\x,0) {$\val$};
}
\node[anchor=west,text=muted,inner sep=0pt,font=\scriptsize] at (-1.86,1.88) {$|z|=2$};
\draw[muted!90,thin](-1.46,1.78)--(-1.12,1.657);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.521\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round]
\node[anchor=west,font=\bfseries\sffamily\small,inner sep=0pt,text=ink] at (0,4.61) {First step in the disc};
\node[anchor=east,inner sep=0pt,text=muted] at (6.34,4.61) {$\tanh(d/2)$};
\draw[muted!27,thin] (0.487692308,0)--(0.487692308,3.54);
\node[below,text=muted,font=\scriptsize] at (0.487692308,0) {$0.70$};
\draw[muted!27,thin] (2.926153846,0)--(2.926153846,3.54);
\node[below,text=muted,font=\scriptsize] at (2.926153846,0) {$0.75$};
\draw[muted!27,thin] (5.364615385,0)--(5.364615385,3.54);
\node[below,text=muted,font=\scriptsize] at (5.364615385,0) {$0.80$};
\node[anchor=west,inner sep=0pt,text=sea] at (0,3.71) {Regular tiling};
\node[anchor=east,inner sep=0pt,text=sea] at (6.34,3.71) {$0.707107$};
\draw[muted!45,thin] (0,3.36)--(6.34,3.36);
\fill[sea] (0.834284559,3.36) circle[radius=2.25pt];
\node[anchor=west,inner sep=0pt,text=muted] at (0,2.34) {Four omitted rays};
\node[anchor=east,inner sep=0pt,text=muted] at (6.34,2.34) {$0.786151$};
\draw[muted!45,thin] (0,1.99)--(6.34,1.99);
\draw[muted,line width=1.15pt,-{Stealth[length=1.55mm]}] (4.689228731,1.99)--(6.34,1.99);
\draw[draw=muted,fill=white,line width=.95pt] (4.689228731,1.99) circle[radius=2.15pt];
\node[anchor=west,inner sep=0pt,text=rust] at (0,0.97) {Rays and outer radius};
\node[anchor=east,inner sep=0pt,text=rust] at (6.34,0.97) {$0.793105$};
\draw[muted!45,thin] (0,0.62)--(6.34,0.62);
\draw[rust,line width=1.15pt,-{Stealth[length=1.55mm]}] (5.028363530,0.62)--(6.34,0.62);
\draw[draw=rust,fill=white,line width=.95pt] (5.028363530,0.62) circle[radius=2.15pt];
\draw[muted!65,thin] (0,0)--(6.34,0);
\end{tikzpicture}
\par\smallskip
{\footnotesize\color{muted}Values rounded to six decimal places.}
\end{minipage}\par\captionof{figure}{The marked triple and the omitted rays. The dashed circle bounds the outer radius. The right panel compares the exact tiling step with the two strict lower bounds for $t_*$, on an enlarged scale.}\label{fig:slits}\end{minipage}\par\medskip
\clearpage
\subsection{The exact uniform error}
\begin{theorem}[Optimal three-point error]\label{thm:error}
For isometries $I:(\Omega,ds_\Omega)\to(\HH,g)$,
\begin{equation}\label{eq:error}
 e_*:=\min_I\ \max_{j\in\{-,0,+\}}|a(Iz_j)-m_j|
 =\frac{c_*-3}{c_*+1}=2t_*^2-1>2\sqrt{\frac{4-\sqrt3}{4+\sqrt3}}-1 .
\end{equation}
Every minimizer gives the same readings $(7+e_*,1-e_*,-1+e_*)$.
There are infinitely many minimizing isometries. Each proper subset
of the triple admits an exact match. All assertions remain true for
orientation-preserving isometries.
\end{theorem}
\begin{proof}
Put $c=c_*$, $s=s_*$, $u=a(Iz_0)$, and let $v$ be the derivative at
$Iz_0$ towards $Iz_+$ per unit length. A unit-speed geodesic on the
hyperboloid has form $P\cosh t+V\sinh t$, so $a(Iz_\pm)=cu\pm sv$
by linearity. The feasible region is precisely $u\in\RR$,
$|v|\le\sqrt{1+u^2}$. Indeed the gradient identity in
Section~\ref{sec:readings} gives every such directional derivative at
$-u+i$, and oriented isometries act transitively on unit tangent frames.

The outer errors are $(cu-3)\pm(sv+4)$. The maximum absolute error is
\[
 E(u,v)=\max\{|u-1|,\ |cu-3|+|sv+4|\}.
\]
Since $c-3=c(1-u)+(cu-3)\le(c+1)E$, equality requires
$1-u=cu-3=E$ and $sv+4=0$. This forces $u=4/(c+1)$,
$v=-4/s$. The pair is feasible, since
\[
 1+u^2-v^2=\frac{(c-3)(c^2+4c+11)}{(c-1)(c+1)^2}>0 .
\]
It gives signed errors $e_*,-e_*,e_*$ as claimed. Postcomposition
with any positive dilation of $\HH$ preserves all readings.
Finally $(c-3)/(c+1)=2t_*^2-1$, so Lemma~\ref{lem:slit} gives
the stated lower bound, approximately $0.258032$.

For the pair assertion, in $\HH$ the points
$\tau_m(t)=e^t(-m+i)/\sqrt{1+m^2}$ have constant reading $m$ and
\[
 \cosh d_g\big(\tau_m(t),\tau_n(s)\big)
  =\sqrt{(1+m^2)(1+n^2)}\cosh(t-s)-mn .
\]
Consequently every distance at least $|\arsh m-\arsh n|$ occurs.
For $(-,0),(0,+),(-,+)$ the minimum values of $\cosh d$ are
$3,3,17$. The required values $c_*,c_*,2c_*^2-1$ are larger.
Oriented isometries are transitive on pairs at each fixed distance.
\end{proof}

\paragraph{Scope of the obstruction.}
If the root reading is fixed, the least error is $c_*-3$, attained
with $u=1$, $v=-4/s_*$. These results concern the pullback of $a$
by isometries. Interpolation by arbitrary solutions of the eikonal
equation is a separate problem.

\paragraph{Forgetting all four labels.}
A normalized Riemann map commutes with quarter-turns by uniqueness.
The first neighbours therefore map to points at distance $d_*$
from the image of the root on two perpendicular geodesics. The unordered readings $\{-1,3,3,7\}$ would force
$\cosh^2 d_*=9$ by Proposition~\ref{prop:star}. This contradicts
Lemma~\ref{lem:slit} without prescribing any reading at the root.

\paragraph{Transporting the arithmetic structure.}
A point and a unit tangent in $\Omega$ determine a unique oriented
isometry $I$ sending this frame to the root and the direction of $A$.
This follows by simple transitivity on unit tangent frames in the disc. Pulling back all walls, observers and $a$ gives the full
arithmetic model on $\Omega$, with labelled centres
$\widetilde D(g)=I^{-1}(g\eps)$. Even if the chosen point is $0$,
Theorem~\ref{thm:error} prevents the original centres $D(g)$ from
carrying these readings simultaneously.
\clearpage
\section{From the tree to a marked wall}\label{sec:foot}
Fix the wall $N_0^\perp$. Its two incident centres $O,JO$ have
common foot $F_0=(e_++e_-)/\sqrt2$. Where does an arbitrary observer
$P$ project on this same wall? The signed-distance calculation of
Section~\ref{sec:readings} and the null basis of Proposition~\ref{prop:dual}
give, for $m=a_0(P)$,
\[
 F_P=\frac{P+mN_0}{\sqrt{1+m^2}}
      =\frac{v e_++u e_-}{\sqrt{2uv}},\qquad
 \cosh d(F_0,F_P)=\frac{u+v}{2\sqrt{uv}} .
\]
With orientation towards $e_+$, the signed position of $F_P$
relative to $F_0$ is $\sigma=\tfrac12\log(v/u)$.
Exchanging complementary divisors reverses $\sigma$. In fact $m$
and $\sigma$ recover $u,v$ since $uv=(1+m^2)/2$.

Now $4uv\sinh^2\sigma=(u-v)^2$. Substituting in
Proposition~\ref{prop:step} gives
\[
 \cosh d(P,A^{-1}P)-3=2(1+m^2)\sinh^2\sigma .
\]
For integral observers the projection is $F_0$ exactly when the
fixed translation moves $P$ to a neighbour, equivalently when
$(A^{-1}P-P)/2$ is a spacelike unit normal. The common locus of
these conditions is the Pell orbit of Section~\ref{sec:fibres}.
This recovers the axis from the very foot used to glue the first
two quadrilaterals.

For example, the three observers with $m=7$ have signed positions
$\log 5,0,-\log 5$ in the order of Figure~\ref{fig:fibres}.
The corresponding pairings with their translates are $579,3,579$.
A signed projection therefore distinguishes the two outer observers
even when both the reading and the displacement agree.

\paragraph{Contributions.}
{\small Mingli Yuan developed the AEG programme, the assignment and
the original dyadic construction. He proposed starting with the hyperbolic
geometry and deriving the arithmetic model from the marking. OpenAI Codex
worked on the proofs, including the prefix and height bounds and the
two-slit comparison, prepared the figures and tests, and drafted most
of the English text. The provenance statement records
related work and overlap. The computations test examples and identities.
The proofs have not been formally verified.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.\par}

{\small\raggedright
}
\end{document}